\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\e}{\mathrm e}
\newcommand{\saw}{\operatorname{saw}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\title[Square-root sawtooth sums]{Square-root sawtooth sums and the questions of Kalinin, Lupercio and Shkolnikov}
\author{Y. T. Miah}
\date{26 December 2026}
\hypersetup{pdftitle={Square-root sawtooth sums and the questions of Kalinin, Lupercio and Shkolnikov},pdfauthor={Y. T. Miah}}
\begin{document}
\begin{abstract}
Kalinin, Lupercio and Shkolnikov asked when the normalized sawtooth sums
\[
 S_N(\mu)=N^{-3/2}\sum_{1<k,l<N}\bigl(\{\mu\sqrt{kl}\}-\tfrac12\bigr)
\]
converge, whether their limiting values are uniformly bounded, and
whether doubling an odd integer parameter doubles its limit.
At $\mu=0$ the sums tend to $-\infty$. For every fixed $\mu\ne0$
we obtain an absolutely convergent divisor series for the limit $S(\mu)$.
It is uniformly bounded, vanishes exactly when $\mu^2$ is irrational,
and satisfies the proposed doubling identity. This extends the known
evaluations at $\mu=\pm2$. For each fixed Fourier harmonic the leading
residue of Kaczorowski and Perelli predicts both the resonant coefficient
and its transition as the parameter varies. By controlling the sharp
cutoff and summing through the jumps of the sawtooth, we obtain the
transition profile on the scale $1/N$. On compact intervals away from
zero and for $p>2$, the measures $N|S_N(\mu)-S(\mu)|^p\,d\mu$ converge
to a sum of point masses at parameters with rational square. Each mass
is the integral of the $p$th power of the absolute value of its profile:
over the real line in the interior, over $[0,\infty)$ at the left
endpoint, and over $(-\infty,0]$ at the right.
\end{abstract}
\maketitle

\section{The limiting sum}

Let $\psi(x)=\{x\}-1/2$, where $\{x\}=x-\lfloor x\rfloor$.
In particular, $\psi(n)=-1/2$ at every integer $n$.
For real $N>2$ put
\[
 \mathcal S_N(\mu)=N^{-3/2}
       \sum_{\substack{k,l\in\mathbb Z\\1<k,l<N}}\psi(\mu\sqrt{kl}).
\]
Kalinin, Lupercio and Shkolnikov asked whether this sequence has a
limit for every real parameter, whether the limiting values have an
absolute bound, and whether the value at twice an odd integer is twice
the value at that integer \cite[p.~42]{KLS2026}. There is already a related size estimate: in
\cite[Lemma~9, (7.4)--(7.5)]{RSM2006}, put both powers equal to
$1/2$ and both dyadic lengths equal to $L$. For fixed positive
$\mu$, the phase parameter is $X=\mu L$; the result bounds even
the sum of absolute row sums by $O_{\mu,\varepsilon}(L^{3/2+\varepsilon})$.
A bound of that order cannot distinguish a nonzero normalized limit
from zero. Kalinin, Lupercio and Shkolnikov proved the value
at $\mu=2$ in \cite[Corollary~6.2]{KLS2026}. Lupercio and
Shkolnikov's stronger remainder \cite[Theorem~7.2]{LSparabola}
already gives a quantitative limit at $2$, and, after accounting for
integer jumps, also at $-2$; see Section~\ref{sec:arithmetic}.
For a second, fixed-frequency antecedent, Kaczorowski and Perelli
\cite[Theorems~1--2]{KPMST} determine the spectrum of the very same
exponential phase as a two-variable Dirichlet series. Their leading
residue predicts the sharp-square coefficient and, at each fixed
harmonic, the detuned kernel (Section~\ref{sec:polar}). Here the
sharp moving cutoff is justified directly; estimates uniform up to growing
frequencies and through near resonances permit summation against the
discontinuous sawtooth. The result below concerns every fixed nonzero
parameter.

The zero parameter is exceptional. For integer $N\ge3$,
\begin{equation}\label{eq:zero}
 \mathcal S_N(0)=-\frac{(N-2)^2}{2N^{3/2}}
               =-\frac{\sqrt N}{2}+O(N^{-1/2}).
\end{equation}
Away from zero the limit has an explicit arithmetic description.
Throughout, a star on a sum with upper bound $\sqrt m$ means that
the term at $b=\sqrt m$, when present, receives weight $1/2$.

\begin{theorem}\label{thm:main}
For each fixed real $\mu\ne0$, the limit
$\saw(\mu)=\lim_{N\to\infty}\mathcal S_N(\mu)$ exists. Set
$c_h=|\mu|h$ and $m_h=c_h^2/4$. Then
\begin{equation}\label{eq:formula}
 \saw(\mu)=\frac{16\sgn(\mu)}{3\pi}
   \sum_{\substack{h\ge1\\m_h\in\mathbb Z}}
     \frac{1}{h c_h^2}
     \sum_{\substack{b\mid m_h\\1\le b\le\sqrt{m_h}}}^{*}b^{3/2}.
\end{equation}
The series converges absolutely. There is an absolute constant $C$
such that $|\saw(\mu)|\le C$ for all $\mu\ne0$.
The value is zero if and only if $\mu^2$ is irrational. In the other
cases it has the sign of $\mu$.
\end{theorem}

\begin{corollary}\label{cor:scaling}
Suppose $\mu^2/4=a/q$ is a positive rational in lowest terms, and put
\[
 h_0=\prod_{p^\alpha\parallel q}p^{\lceil\alpha/2\rceil}.
\]
Then
\begin{equation}\label{eq:scaling}
 \saw(\mu)=h_0^{-1}\saw(\mu h_0).
\end{equation}
In particular, $\saw(2d)=2\saw(d)$ for every odd integer $d$.
\end{corollary}

The relevant resonance is rationality of the square of the parameter.
Thus an irrational parameter such as $\sqrt2$ can have a nonzero
limit. The absolute bound in Theorem~\ref{thm:main} concerns the
limiting values; convergence is asserted with $\mu$ fixed.

For example, $\mu=\sqrt2$ has $\mu^2/4=1/2$, so precisely the
even $h$ survive. By contrast $\mu=\sqrt[3]{2}$ has no surviving
index, and at $\mu=2$ every positive index survives. The latter case
recovers the earlier constant, with the diagonal divisor counted only
half (Proposition~\ref{prop:two}).

The proof first evaluates the exponential sum with phase $c\sqrt{kl}$.
Triangular summation makes the stationary points explicit after one
Fourier transformation. For fixed $c$, only exact resonances survive.
To recover $\psi$, however, one must also control frequencies that
approach resonances as the Fourier index grows. We group these
frequencies by a common nearest integer, and use this estimate to
justify smoothing at the jumps. Write $\e(x)=\exp(2\pi i x)$ and
$\|x\|=\dist(x,\mathbb Z)$.

\section{A triangular exponential sum}\label{sec:exponential}

For $c>0$ and integer $N\ge2$, let
\[
 T(c,N)=\sum_{1\le k,l\le N}\e(c\sqrt{kl}),\qquad y=c^2/4.
\]
When $y$ is not an integer, the sum on the right of
\eqref{eq:fixedlimit} below is empty.

\begin{proposition}\label{prop:exponential}
For every fixed $c>0$,
\begin{equation}\label{eq:fixedlimit}
 \lim_{N\to\infty}N^{-3/2}T(c,N)
 =\frac{32\e(-1/8)}{3\sqrt2\,c^2}
       \sum_{\substack{1\le b\le c/2\\y/b\in\mathbb Z}}^{*}b^{3/2}.
\end{equation}
Moreover, for every $\epsilon>0$, uniformly for $c\ge1$ and $N\ge2$,
\begin{equation}\label{eq:uniform}
 |T(c,N)|\ll_\epsilon
  N^{3/2}c^{-1/2+\epsilon}
  +N\log^2(2cN)+\sqrt{Nc}\,c^\epsilon.
\end{equation}
\end{proposition}

\subsection{Fourier transformation on the triangle}

For each $k$ this is a one-variable van der Corput transformation:
dual integers $b$ arise as values of the derivative, as in the
$B$-process of \cite{GK1991}. General treatments distinguish an
interior saddle from stationary endpoints; see, for example,
\cite{Vandehey}. Here the substitution $x=(t+x_0)^2$ evaluates
the quadratic phase without a remainder. What still needs estimating
is the aggregate cost as \emph{both} endpoints move with $k$ and $b$.

By symmetry, twice the sum over $1\le k<N$, $k\le l\le N$, with half
weight at the two $l$ endpoints, differs from $T(c,N)$ by $O(N)$.
The difference consists of boundary and diagonal terms, each of
modulus one. For fixed $k$, periodize the function
$\e(c\sqrt{kx})$ cut to $[k,N]$. Symmetric Fourier summation at zero
gives the average of the two one-sided limits, and hence exactly the
half-weighted sum. Thus the transformed terms are
\begin{equation}\label{eq:Ib}
 I_b(k)=\int_k^N\e(c\sqrt{kx}-bx)\,dx,\qquad b\in\mathbb Z,
\end{equation}
where the sum over $b$ is taken symmetrically.

Put $B=\lceil2(c+1)\rceil$. For $|b|>B$, integration by parts gives
endpoint terms with denominator
$2\pi i(c\sqrt{k}/(2\sqrt{x})-b)$. At $x=k,N$ the factors
$\e(-bx)$ are one. The leading terms with denominator $-b$ therefore
cancel when $b$ and $-b$ are paired. The remaining endpoint terms are
$O(c/b^2)$. The integral after integration by parts has the same bound:
the function $c\sqrt{k}/(2\sqrt{x})$ is decreasing, has total variation
at most $c/2$, and its distance from $b$ is comparable to $|b|$.
Summing the paired tails gives $O(1)$ for each $k$.

For $-B\le b\le0$, the phase derivative is positive and decreasing,
and integration by parts in the same monotone derivative gives
\[
 |I_b(k)|\ll
       \bigl(|b|+c\sqrt{k/N}\bigr)^{-1}.
\]
The terms with $b\ne0$ sum to $O(N\log(2B))$. The terms with $b=0$
sum to $O(N/c)$, since $\sum_{k\le N}k^{-1/2}\ll\sqrt N$.
It remains to consider $1\le b\le B$.

\subsection{The two Fresnel endpoints}

Set
\[
 x_0=\frac{c\sqrt k}{2b},\qquad
 u=\sqrt k-x_0,\quad v=\sqrt N-x_0,\quad
 K_b=\frac{4b^2N}{c^2}.
\]
The change of variable $t=\sqrt x-x_0$ completes the square exactly:
\begin{equation}\label{eq:square}
 I_b(k)=\e(yk/b)\int_u^v(2x_0+2t)\e(-bt^2)\,dt.
\end{equation}
The integral of $2t\e(-bt^2)$ is $O(1/b)$ by its explicit
antiderivative. Gaussian damping, followed by a limit, gives
\[
 \int_{-\infty}^{\infty}\e(-bt^2)\,dt
       =\frac{\e(-1/8)}{\sqrt{2b}}.
\]
For $z>0$, scaling and then integration by parts give the tail estimate
\begin{equation}\label{eq:fresnel}
 \left|\int_z^\infty\e(-bt^2)\,dt\right|
       \ll \min\bigl(b^{-1/2},(bz)^{-1}\bigr).
\end{equation}
The same bound applies to the negative half-line by symmetry.
These are Fresnel integrals in the convention $\e(t)=e^{2\pi it}$;
compare \cite[\S7.12(ii)]{DLMF7}. In particular the factor
$1/\sqrt{2b}$ belongs to the complete line, not to either half-line.

The stationary point belongs to the interval precisely when
$b\le c/2$ and $k\le K_b$. Consequently the main term of
\eqref{eq:square} is
\begin{equation}\label{eq:mainterm}
 \frac{c\sqrt k}{\sqrt2\,b^{3/2}}\,
       \e(yk/b-1/8)\,
       \mathbf1^{*}_{b\le c/2}\mathbf1_{k\le K_b}.
\end{equation}
The first indicator has value $1/2$ at equality. At the upper
endpoint $k=K_b$ the correct value is also half. We have used the
full value there in \eqref{eq:mainterm}; at most one integer $k$
per $b$ is affected, and its extra half is included in the error
bound below. The triangular sum omits $k=N$, so the interval with
both endpoints coincident creates no additional main term.

From \eqref{eq:fresnel}, the lower-end error, away from $2b=c$, is
at most a constant times
\begin{equation}\label{eq:lowererror}
 \min\left(\frac{c\sqrt k}{b^{3/2}},
                    \frac{c}{b|2b-c|}\right).
\end{equation}
At $2b=c$ the half-line contribution is exact and there is no
lower-end error. Suppose first that $c\ge1$. Separate one closest
positive integer $b$ to $c/2$. It is comparable to $c$, and the first
bound in \eqref{eq:lowererror}, summed over $k$, is
$O(N^{3/2}c^{-1/2})$. For every other $b$ the second bound has a
harmonic sum $O(\log(2B))$: below $c/4$ it is $O(1/b)$, and near
$c/2$ it is bounded by a constant times $1/|2b-c|$.
Thus the other lower-end errors total $O(N\log(2B))$.

There is also a sharper conclusion when $c$ is fixed. The separated
closest $b$ either satisfies $2b=c$, with zero error, or has a fixed
nonzero distance from $c/2$. In the latter case the second bound in
\eqref{eq:lowererror} gives $O_c(N)$. Hence the entire lower-end
error is $O_c(N)$ for fixed $c$. Keeping these two estimates separate
allows $c/2$ to approach an integer arbitrarily closely in the
uniform assertion.

The upper-end error for a pair $(k,b)$ is at most a constant times
\begin{equation}\label{eq:uppererror}
 \min\left(\frac{c\sqrt k}{b^{3/2}},
       \frac{\sqrt k(\sqrt k+\sqrt{K_b})}{b|k-K_b|}\right),
\end{equation}
where the first bound is used at equality. For $c\ge1$ and $b\le B$
we have $K_b\ll N$. The terms with $|k-K_b|\ge1$, summed over $k$,
cost $O(N\log(2N)/b)$. At most two integers remain. If $K_b<1/2$,
only $k=1$ can be within distance one, and the second expression
in \eqref{eq:uppererror} is $O(1/b)$. If $K_b\ge1/2$, these integers
satisfy $k\le3K_b$, so the first expression is $O(\sqrt{N/b})$.
Summing over $b\le B$ gives
\begin{equation}\label{eq:uppercost}
 O\bigl(N\log^2(2cN)+\sqrt{Nc}\bigr).
\end{equation}
The $O(1/b)$ term from the odd part of \eqref{eq:square} is included
in this bound.

These estimates also cover a stationary point outside $[k,N]$:
the integral is then the difference of the appropriate Fresnel
tails. If $0<c<1$ is fixed, every positive $b$ has phase derivative
bounded away from zero in \eqref{eq:Ib}, since
$c\sqrt{k}/(2\sqrt{x})\le c/2<1/2$. The finitely many positive
frequencies therefore have total $O_c(N)$; the symmetric tails and
nonpositive frequencies were already estimated. In all cases the
combined errors are $o_c(N^{3/2})$ for fixed $c>0$. For $c\ge1$
they are bounded by the right side of \eqref{eq:uniform}.

\subsection{Exact resonances at a fixed frequency}

We sum \eqref{eq:mainterm} over $k$. For fixed $b,c$ with
$y/b\notin\mathbb Z$, bounded geometric partial sums and partial
summation imply
\[
 \sum_{k\le K_b}\sqrt k\,\e(yk/b)=O_{b,c}(\sqrt N).
\]
If $y/b$ is an integer, then instead
\[
 \sum_{k\le K_b}\sqrt k
       =\frac23 K_b^{3/2}+O(\sqrt N).
\]
For an active main term $b\le c/2$ we have $K_b\le N$.
The omission of $k=N$ when necessary changes the sum by
$O(\sqrt N)$. Substituting $K_b=4b^2N/c^2$, multiplying by the
coefficient in \eqref{eq:mainterm}, and restoring the symmetry
factor two gives
\[
 2\frac{c}{\sqrt2\,b^{3/2}}\frac23
       \left(\frac{4b^2N}{c^2}\right)^{3/2}\e(-1/8)
   =\frac{32N^{3/2}\e(-1/8)}{3\sqrt2\,c^2}b^{3/2}.
\]
There are only finitely many $b$ for fixed $c$.
This proves \eqref{eq:fixedlimit}.

\subsection{Grouping the near resonances}

To prove \eqref{eq:uniform}, it remains to bound the main terms
uniformly. We may assume $c\ge2$; for $1\le c<2$ the preceding
endpoint estimates suffice, and the possible bounded main range
is covered by $O(N^{3/2})$.

For $b\le c/2$ with $K_b\ge1$, geometric partial sums give the
following bound for the sum of \eqref{eq:mainterm} over $k$:
\begin{equation}\label{eq:geometric}
 \ll \frac{\sqrt N}{\sqrt b}
          \min\bigl(K_b,\|y/b\|^{-1}\bigr).
\end{equation}
At zero distance the second option is interpreted as infinite.
Indeed, partial summation bounds the weighted sum by
$O(\sqrt{K_b}\min(K_b,\|y/b\|^{-1}))$, and multiplication by
$c/b^{3/2}$ leaves the factor in \eqref{eq:geometric}.

Choose one nearest positive integer $m$ to $y=c^2/4$.
First consider the $b$ for which $m$ is a nearest multiple of $b$
to $y$. Each such $b$ divides $m$. The first alternative in
\eqref{eq:geometric} is
\[
 O\left(\frac{N^{3/2}b^{3/2}}{c^2}\right)
       =O(N^{3/2}c^{-1/2}),
\]
because $b\le c/2$. The number of these $b$ is at most the divisor
function $d(m)$. Since $m\ll c^2$, the elementary divisor bound,
with its exponent chosen sufficiently small, gives a total
$O_\epsilon(N^{3/2}c^{-1/2+\epsilon})$.

For every remaining $b$ choose a nearest multiple $j$ of $b$ to $y$.
It is positive: $y\ge b\ge1$, and zero cannot be a nearest
multiple in this range. Since $m$ was a nearest integer and is
not a nearest multiple for this $b$,
\[
 \frac12\le |j-y|\le b/2.
\]
This remains valid when nearest integers tie. The second
alternative in \eqref{eq:geometric} is at most
$O(\sqrt{Nb}/|j-y|)$. For fixed $j$, at most $d(j)$ values of $b$
occur. Also $b\le c/2$ and $j\ll c^2$. Hence their total is
\[
 \ll \sqrt{Nc}
       \sum_{\substack{j\in\mathbb Z_{>0}\\1/2\le|j-y|\le c}}
                  \frac{d(j)}{|j-y|}
 \ll_\epsilon \sqrt{Nc}\,c^\epsilon.
\]
Here the divisor bound absorbs the harmonic logarithm after a
small change in its exponent. Combining this estimate with
\eqref{eq:uppercost} and the lower-end estimates proves
\eqref{eq:uniform}, and completes Proposition~\ref{prop:exponential}.

\subsection{The leading residue and the sharp square}\label{sec:polar}
The spectrum and the divisor coefficient in \eqref{eq:fixedlimit}
have an exact antecedent. Take both functions in
\cite[(1.3)--(1.10), Theorems~1--2, (4.1)]{KPMST} to be the
Riemann zeta function, with both exponents $1/2$. Their series is
\[
 D(s,t;c)=\sum_{k,l\ge1}\frac{\e(-c\sqrt{kl})}{k^s l^t}.
\]
For $c>0$ its spectrum is $c=2\sqrt m$, $m\in\mathbb N$. On
the leading plane $s+t=a=3/2$, its coefficient of
$(s+t-a)^{-1}$ is
$\sqrt2\,\e(1/8)\sum_{uv=m}u^{s-1}v^{t-1}$.
Here both conductors and root numbers are one and the leading
structural coefficient in (4.1) of that paper is one.

To project this known residue onto a square cutoff, observe that
for $0<\sigma<a$ and $x>0$,
\[
 \frac1{2\pi i}\int_{\Re s=\sigma}\frac{x^s}{s(a-s)}\,ds
     =a^{-1}\min(1,x^a).
\]
Close to the left or right according as $x>1$ or $x<1$; absolute
convergence gives the value at $x=1$ by continuity. Substitution of
$t=a-s$ and the scalar square kernel $1/(s t)$ weights an ordered
pair $uv=m$ by $\min(u,v)^a/(a m)$. Pairing the two orders, with
half weight at equality in the resulting restricted sum, gives
\[
 \frac{4\sqrt2\,\e(1/8)}{3m}
        \sum_{\substack{b\mid m\\b\le\sqrt m}}^{*}b^{3/2}.
\]
This is precisely the conjugate of \eqref{eq:fixedlimit}, since the
series here uses the negative exponential.

The same residue also predicts the transition at each fixed harmonic.
For a smooth compactly supported weight $W(x,y)$ on the positive quadrant,
let $\widetilde W$ be its double Mellin transform with powers $x^{s-1}y^{t-1}$.
The projected weight of an ordered pair $uv=m$ is
\[
 \frac1{2\pi i}\int_{\Re s=\sigma}
       u^{s-1}v^{a-s-1}\widetilde W(s,a-s)\,ds
   =m^{a-1}\int_0^\infty z^{a-1}W(vz,uz)\,dz .
\]
Indeed, set $x=wy$ in the double transform, invert in $w$ at $v/u$,
and put $y=uz$. Pair this ray measure with the square indicator times
$\e(-h\tau\sqrt{xy})$, by cutoff approximation. When
$h\mu_0=2\sqrt m$, its value is $b^a\chi(-2b\tau/\mu_0)/(am)$
for $b=\min(u,v)$, where $\chi(z)=\tfrac32\int_0^1t^{1/2}\e(zt)\,dt$.
Thus the kernel of Section~\ref{sec:profile}, with conjugation for
the positive exponential, is already encoded in the known pole.
Projecting that pole is not a contour-shift estimate for the full
double series. It does not justify the sharp moving sum, the uniform
remainder near resonance, or the bound \eqref{eq:uniform} needed
to sum the growing Fourier indices of the sawtooth.

\section{Smoothing the discontinuity}\label{sec:smoothing}

Changing $1<k,l<N$ to $1\le k,l\le N$ for integer $N$ changes the
normalized sawtooth sum by $O(N^{-1/2})$. The same is true on
passing between real $N$ and its adjacent integer: only $O(N)$
terms change, and the normalization changes by a relative $O(1/N)$.
It therefore suffices to work with the latter square and integer $N$.

Fix $\mu\ne0$. Set
\begin{equation}\label{eq:cutoffs}
 \delta=N^{-17/32},\qquad H=\lceil N^{9/16}\rceil.
\end{equation}
Choose a fixed even, nonnegative, smooth function $\rho$ supported
on $[-1,1]$ with integral one. Let $\psi_\delta$ be the periodic
convolution of $\psi$ with the rescaling
$\rho_\delta(t)=\delta^{-1}\rho(t/\delta)$. For sufficiently large
$N$ we have $\delta<1/8$. Since $\psi$ is linear off its jumps and
$\rho$ has zero first moment,
\[
 \psi_\delta(x)=\psi(x)\quad\hbox{if }\|x\|>\delta,\qquad
 |\psi_\delta(x)-\psi(x)|\ll1\quad\hbox{for all }x.
\]
The second assertion includes integers, where the original
sawtooth differs from the midpoint value of its Fourier series.

\begin{lemma}\label{lem:smoothing}
For fixed $\mu\ne0$,
\[
 N^{-3/2}\sum_{1\le k,l\le N}
   \bigl|\psi_\delta(\mu\sqrt{kl})-\psi(\mu\sqrt{kl})\bigr|
       \longrightarrow0.
\]
\end{lemma}

\begin{proof}
Use the Fej\'er kernel
\[
 F_L(x)=\frac1L
       \left(\frac{\sin(\pi Lx)}{\sin(\pi x)}\right)^2
       =\sum_{|h|<L}\left(1-\frac{|h|}{L}\right)\e(hx),
 \qquad L=\left\lfloor\frac1{4\delta}\right\rfloor.
\]
For $L$ large, $F_L(x)/L$ is bounded below by an absolute
positive constant on $\|x\|\le\delta$. This follows from the sine
quotient on $|\pi Lx|\le\pi/4$, including its removable value at
zero. Thus a fixed multiple of $F_L/L$ majorizes the indicator
of this neighborhood. Its Fourier coefficients are $O(\delta)$.
The number of exceptional pairs is consequently at most
\begin{equation}\label{eq:exception}
 \ll \delta\left(N^2+
          \sum_{h\le1/\delta}|T(|\mu|h,N)|\right).
\end{equation}

Apply \eqref{eq:uniform} with $\epsilon=1/8$. For
$h\le H$ and $c_h=|\mu|h\ge1$, it gives
\begin{equation}\label{eq:modes}
 N^{-3/2}|T(c_h,N)|
       \ll_\mu h^{-1/4}+N^{-1/4}.
\end{equation}
For the first term of \eqref{eq:uniform}, $c_h^{-3/8}$ is more
than sufficient. The middle term is
$O_\mu(N^{-1/2}\log^2 N)$. The last is
$O_\mu(N^{-1}H^{5/8})=O_\mu(N^{-1+45/128})$, also smaller
than $N^{-1/4}$. The finitely many positive $h$ with $c_h<1$
have bounded normalized sums for fixed $\mu$, by
\eqref{eq:fixedlimit}.

Since $1/\delta\le H$ for large $N$, division of
\eqref{eq:exception} by $N^{3/2}$ yields
\[
 O_\mu\left(N^{-1/32}+\delta^{1/4}
                       +N^{-1/4}+\delta\right)=o_\mu(1).
\]
This estimate counts exact integer phases as well as nearby ones,
and proves the lemma.
\end{proof}

At the exact jumps the convention can in fact be checked uniformly
in the parameter. When $\mu^2$ is irrational no term is an integer.
Otherwise write $\mu^2=A/B$ in lowest terms and put
$q=\operatorname{sf}(AB)$, where $\operatorname{sf}$ takes the
squarefree part. For squarefree $d$, let
$u_d=\lfloor\sqrt{N/d}\rfloor$, so $u_d=0$ for $d>N$.
If $\mu\sqrt{kl}$ is an integer and
$\operatorname{sf}(k)=d$, then $\operatorname{sf}(l)=\operatorname{sf}(qd)$.
The map $d\mapsto\operatorname{sf}(qd)$ permutes all positive
squarefree integers and is its own inverse. Cauchy's inequality gives
\[
 \#\{1\le k,l\le N:\mu\sqrt{kl}\in\mathbb Z\}
 \le\sum_{d\ {\rm squarefree}}u_d u_{\operatorname{sf}(qd)}
 \le\sum_{d\ {\rm squarefree}}u_d^2.
\]
Every nonzero integer parameter attains this bound. The count of
squarefree integers up to $x$ is $x/\zeta(2)+O(\sqrt{x})$.
Replacing the squared floors by $N/d$ costs $O(N)$ in total,
since $\sum_{d\le N}\sqrt{N/d}\ll N$. Partial summation gives
\[
  \max_{\mu\in\mathbb R\setminus\{0\}}
     \#\{1\le k,l\le N:\mu\sqrt{kl}\in\mathbb Z\}
  =\frac{N\log N}{\zeta(2)}+O(N).
\]
Thus the normalized defect of oddness caused by exact jumps tends
to zero uniformly for nonzero $\mu$, although the normalized
sums themselves need not converge uniformly. At an integer parameter
the sums at opposite signs add to
$-(\log N)/(\zeta(2)\sqrt N)+O(N^{-1/2})$.
In fact every fixed $\mu\ne0$ with rational square has
$\asymp_\mu N\log N$ integer pairs. Write
$|\mu|=u\sqrt q/v$ with $q$ squarefree and $u,v$ positive integers.
Take $k=vqk'$, $l=vl'$ and $k',l'\le N/(vq)$. Whenever
$k'l'$ is a square, $|\mu|\sqrt{kl}=uq\sqrt{k'l'}$ is an integer.
The square-product count just proved gives the lower bound; changing
to the strict square costs $O(N)$. Since the limiting function is
odd, the larger in modulus of the two fixed-parameter errors at
$\mu$ and $-\mu$ is therefore $\gg_\mu N^{-1/2}\log N$ for every
large $N$. This does not identify which sign gives the larger error.
These counts do not bound near-integer phases; that is the purpose of
Lemma~\ref{lem:smoothing}.

\begin{proof}[Proof of the formula in Theorem~\ref{thm:main}]
Write $\widehat\rho(\xi)=\int_{\mathbb R}\rho(t)\e(-\xi t)\,dt$.
The smooth sawtooth has the absolutely convergent sine expansion
\begin{equation}\label{eq:fourier}
 \psi_\delta(x)=
    -\sum_{h\ge1}\frac{\widehat\rho(\delta h)}{\pi h}
                          \sin(2\pi h x).
\end{equation}
Evenness makes $\widehat\rho$ real. Its rapid decay implies that
the total normalized contribution from $h>H$, bounded before
normalization by the number $N^2$ of summands, is
\[
 O_J\bigl(\sqrt N\,(\delta H)^{-J}\bigr).
\]
As $\delta H\asymp N^{1/32}$, this tends to zero for any fixed
$J>16$.

For $h\le H$, multiply \eqref{eq:modes} by $1/h$. The total
contribution of its $N^{-1/4}$ term is
$O_\mu(N^{-1/4}\log N)$. The remaining terms have the summable
majorant $O_\mu(h^{-5/4})$, apart from finitely many fixed small
$h$ already covered by \eqref{eq:fixedlimit}. It follows that
we may first pass to the limit in any fixed finite set of
frequencies in \eqref{eq:fourier}, and then let that set increase.
For completeness, the tail between a fixed index $A$ and $H$
is bounded by
$O_\mu(\sum_{h>A}h^{-5/4})+
 O_\mu(N^{-1/4}\log N)$; this proves the claimed interchange
without an assumption on the rate of approach to resonance.
Also $\widehat\rho(\delta h)\to1$ for each fixed $h$.

For positive $\mu$, Proposition~\ref{prop:exponential} and
$\operatorname{Im}\e(-1/8)=-1/\sqrt2$ show that the limiting
contribution at $h$ is
\[
 \frac{16}{3\pi h c_h^2}
       \sum_{\substack{1\le b\le c_h/2\\m_h/b\in\mathbb Z}}^{*}b^{3/2}.
\]
The condition $m_h/b\in\mathbb Z$ with integer $b\ge1$ implies
that $m_h$ is an integer; in that case it says $b\mid m_h$,
and $c_h/2=\sqrt{m_h}$. For negative $\mu$ the exponential sum
is the complex conjugate of the positive one, so its imaginary
part changes sign. This conjugation is applied to the smoothed
series, after Lemma~\ref{lem:smoothing}; it does not assume
that $\psi$ is odd at its jumps. We have therefore obtained
\eqref{eq:formula} for both signs of $\mu$, with convergence
justified by the preceding tail estimates.
\end{proof}

\subsection{A quantitative estimate at each fixed resonant parameter}

\begin{proposition}\label{prop:resonant-rate}
If $\mu\ne0$ is fixed and $\mu^2$ is rational, then for every
$\varepsilon>0$,
\[
 \mathcal S_N(\mu)=\saw(\mu)+O_{\mu,\varepsilon}(N^{-1/2+\varepsilon}).
\]
The implicit constant need not be uniform in $\mu$. At $\mu=\pm2$
the polylogarithmic bound discussed in Section~\ref{sec:arithmetic}
is sharper.
\end{proposition}

\begin{proof}
Work first with the full square and $\mu>0$. Write
$\mu^2/4=A/Q$ in lowest terms and $\alpha=\mu/2$.
Let $L_h$ be the right hand side of \eqref{eq:fixedlimit} at
$c=\mu h$. The elementary divisor bound gives
$|L_h|\ll_{\mu,\xi}h^{-1/2+\xi}$ for every $\xi>0$, since each
active $b\le c/2$ contributes $O(c^{-1/2})$. Put
$b_h=\|\alpha h\|^{-1}$ when $\alpha h\notin\mathbb Z$, and
$b_h=0$ when $\alpha h\in\mathbb Z$. We claim
\begin{equation}\label{eq:resolved-modes}
 |T(\mu h,N)-N^{3/2}L_h|
 \ll_{\mu,\xi} N\bigl(\log^2(2hN)+b_h\bigr)
                         +\sqrt{Nh}\,h^\xi .
\end{equation}
In the grouping after \eqref{eq:geometric}, a nonresonant nearest
multiple $j$ now satisfies $|j-y|\ge1/Q$, including the nearest
integer to $y=Ah^2/Q$ if this is not an integer. The sum over such
$j$ costs $O_{\mu,\xi}(c^\xi)$ by the divisor bound and harmonic
summation. This part thus costs $O_{\mu,\xi}(\sqrt{Nc}\,c^\xi)$.
At exact resonances use
$\sum_{k\le K_b}\sqrt k=\frac23K_b^{3/2}+O(\sqrt{K_b})$,
valid even for $0<K_b<1$. The resulting errors sum to
$O(\sum_{b\le c/2}\sqrt{N/b})=O(\sqrt{Nc})$.
For the lower Fresnel endpoint, the nearest $b$ contributes
$O_\mu(Nb_h)$ by \eqref{eq:lowererror}, with zero error at exact
equality; the other $b$ give $O(N\log(2c))$. The upper endpoint is
already covered by \eqref{eq:uppercost}. The finitely many
$h$ with $c<1$ have no stationary term and cost $O_\mu(N)$,
as shown following \eqref{eq:uppercost}. This proves
\eqref{eq:resolved-modes}.

For rational $\alpha$ the nonzero distances $\|\alpha h\|$ are
bounded below. If $\alpha$ is quadratic irrational, then
$\|\alpha j\|\gg_\mu 1/j$: for the nearest integer $m$,
$|Aj^2-Qm^2|\ge1$ and $\alpha j+m\ll_\mu j$. Thus in
$H\le h<2H$ the points $\alpha h\bmod1$ have separation
$\gg_\mu1/H$ from one another and from zero. Ordering their
distances to zero gives $\sum_{h\asymp H}b_h\ll_\mu H\log(2H)$,
hence in both cases
\begin{equation}\label{eq:boundary-spacing}
 \sum_{h\le X}\frac{b_h}{h}\ll_\mu\log^2(2X).
\end{equation}

Use the same smoothing kernel as before, now with $\delta=N^{-1}$.
The normalized cost of replacing the sawtooth is
$O_{\mu,\xi}(N^{-1/2+\xi})$: in \eqref{eq:exception} sum
\eqref{eq:uniform} over $h\le N$ with the factor $\delta N^{-3/2}$.
The zero mode costs $N^{-1/2}$, and the three terms of
\eqref{eq:uniform} cost respectively $O_{\mu,\xi}(N^{-1/2+\xi})$,
$O_\mu(N^{-1/2}\log^2(2N))$ and $O_{\mu,\xi}(N^{-1/2+\xi})$.
Finitely many small $h$ are harmless. Truncate the smoothed
Fourier series at $H=N^{1+\eta}$ with a fixed small $\eta>0$.
The tail is $O_j(\sqrt N(\delta H)^{-j})$, so it is
$O(N^{-1/2})$ for sufficiently large fixed $j$.
In the remaining series divide \eqref{eq:resolved-modes} by
$hN^{3/2}$, sum, and use \eqref{eq:boundary-spacing} and
$|\widehat\rho|\le1$. The error is
\[
 O_{\mu,\xi}\bigl(N^{-1/2}\log^3(2HN)
                         +N^{-1}H^{1/2+\xi}\bigr).
\]
Finally, replacing the smoothed coefficients of the limiting series
by the full ones costs
\[
 \ll_{\mu,\xi}\sum_{h\ge1}h^{-3/2+\xi}\min(1,h/N)
         +\sum_{h>H}h^{-3/2+\xi}
 \ll_{\mu,\xi}N^{-1/2+\xi}\quad (0<\xi<1/2),
\]
using $|1-\widehat\rho(u)|\ll\min(1,|u|)$.
Choose $\eta,\xi$ small enough for the prescribed $\varepsilon$.
Complex conjugation of the smoothed sums proves the same bound
for negative $\mu$, and the endpoint adjustments cost $O(N^{-1/2})$.
\end{proof}

\subsection{Almost every parameter}

\begin{proposition}\label{prop:metric-rate}
For Lebesgue-almost every real $\mu$, for each $\varepsilon>0$,
\[
 \mathcal S_N(\mu)=O_{\mu,\varepsilon}(N^{-1/2+\varepsilon}).
\]
This is a fixed-parameter estimate on a set of full measure, not a
uniform estimate on intervals of parameters.
\end{proposition}

\begin{proof}
It suffices to work on any compact interval $I\subset(0,\infty)$.
Put $\alpha=\mu/2$, $\beta=\mu^2/4$, and exclude the null set on
which $\beta$ is rational. The same proof of
\eqref{eq:resolved-modes} gives the nonresonant bound
\begin{align}
 |T(\mu h,N)|\ll_{\mu,\xi}{}&
 N\bigl(\log^2(2hN)+\|\alpha h\|^{-1}\bigr)\nonumber\\
 &+\sqrt{Nh}\, h^\xi\bigl(1+\|\beta h^2\|^{-1}\bigr).
 \label{eq:two-distances}
\end{align}
Indeed, only the nearest integer $m$ to $y=\beta h^2$ requires
a new bound: every $b$ grouped there divides $m$ and contributes
$O(\sqrt{Nc}/|m-y|)$ by \eqref{eq:geometric}. The other groups
are unchanged. This argument applies for $c=\mu h\ge2$;
the remaining finitely many frequencies have no interior stationary
main term and already have $O_\mu(N)$ error for fixed $\mu$.

For either $t_h=\alpha h$ or $t_h=\beta h^2$,
\[
 |\{\mu\in I:\|t_h\|<u\}|\ll_I u
 \qquad(0<u<1/2).
\]
To see this, change variables to $\alpha$ or $\beta$, with bounded
Jacobian on $I$, and count the translated intervals in the image.
Fix $\eta>0$. The Borel--Cantelli lemma gives
$\|t_h\|^{-1}\le h^{1+\eta}$ for all sufficiently large $h$ off
a null set. Also
$\int_I\min(h^{1+\eta},\|t_h\|^{-1})\,d\mu\ll_{I,\eta}\log(2h)$
by integration over level sets. Thus on each block $Y\le h<2Y$ the
truncated reciprocal sum has integral $O(Y\log(2Y))$. Markov's
inequality at $Y^{1+\eta}$ and Borel--Cantelli on the dyadic blocks
give, for almost every $\mu$ and both choices of $t_h$,
\[
  \sum_{Y\le h<2Y}\|t_h\|^{-1}\ll_{\mu,\eta} Y^{1+\eta}
  \qquad(Y=2^j).
\]
No independence between frequencies or between the two distances
is used. Divide \eqref{eq:two-distances} by $hN^{3/2}$, sum
dyadically up to $H$, and obtain
\[
 \ll_{\mu,\eta,\xi}
 N^{-1/2}\bigl(\log^3(2HN)+H^\eta\bigr)
       +N^{-1}H^{1/2+\eta+\xi}.
\]
Use $\delta=N^{-1}$ and $H=N^{1+\eta}$ as in the preceding
proposition; its smoothing and truncation bounds did not assume
rationality. Taking $\eta,\xi$ sufficiently small gives the result.
Countably many compact intervals cover the positive line, and
countably many positive $\eta,\xi$ tending to zero suffice
for all $\varepsilon>0$. Negative parameters follow by conjugation
of the smoothed series.
\end{proof}

\begin{corollary}\label{cor:algebraic-rate}
For a fixed real $\mu$ with $\mu^2$ algebraic irrational and
each $\varepsilon>0$ one has
$\mathcal S_N(\mu)=O_{\mu,\varepsilon}(N^{-1/4+\varepsilon})$.
\end{corollary}

\begin{proof}
Both $\alpha=|\mu|/2$ and $\beta=\mu^2/4$ are algebraic
irrationals. Roth's theorem \cite{Roth1955} gives
$\|q\theta\|\gg_{\theta,\xi}q^{-1-\xi}$ for either $\theta$
and every positive integer $q$. On $Y\le h<2Y$, the points
$h\alpha$ modulo one are therefore separated from one another
and from zero by $\gg_{\mu,\xi}Y^{-1-\xi}$, while the
$h^2\beta$ are separated by $\gg_{\mu,\xi}Y^{-2-2\xi}$.
Ordering the distances to zero bounds their reciprocal sums
respectively by $O_{\mu,\xi}(Y^{1+\xi}\log(2Y))$ and
$O_{\mu,\xi}(Y^{2+2\xi}\log(2Y))$.
Take $A=\sqrt N$. Up to $h\le A$, sum \eqref{eq:two-distances}
with the weights $1/(hN^{3/2})$ using these two estimates to get
\[
 \ll_{\mu,\xi}N^{-1/2}\bigl(\log^3(2AN)+A^{2\xi}\bigr)
                 +N^{-1}A^{3/2+4\xi}.
\]
Between $A$ and $H=N^{1+\xi}$ use the unconditional
\eqref{eq:uniform} instead; the corresponding bound is
\[
 \ll_{\mu,\xi} A^{-1/2+\xi}
        +N^{-1/2}\log^3(2HN)+N^{-1}H^{1/2+\xi}.
\]
The smoothing and truncation estimates are unchanged. Taking
sufficiently small $\xi>0$ proves the result. This argument
does not furnish effective constants from Roth's theorem.
\end{proof}

\section{Arithmetic of the limiting values}\label{sec:arithmetic}

We finish the remaining conclusions of Theorem~\ref{thm:main}
and prove Corollary~\ref{cor:scaling}.

If $\mu^2$ is irrational, none of the numbers
$m_h=\mu^2h^2/4$ is an integer, so \eqref{eq:formula} is zero.
If $\mu^2/4=a/q$ is a positive reduced rational, then
$m_h$ is integral exactly when $q\mid h^2$. Writing the prime
factorization of $q$ shows that this is equivalent to $h_0\mid h$,
with $h_0$ as in Corollary~\ref{cor:scaling}.
There are then active terms, and every inner sum is positive:
the divisor $b=1$ occurs, with a positive weight even if $m_h=1$.
This proves the sign and zero assertions.

At every active frequency $c_h\ge2$. For a positive integer
$m=c^2/4$ and $c\ge2$, the divisor bound gives
\[
 \frac1{c^2}\sum_{\substack{b\mid m\\b\le\sqrt m}}^{*}b^{3/2}
       \le \frac{(c/2)^{3/2}d(m)}{c^2}
       \ll c^{-1/4},
\]
where we used $d(m)\ll m^{1/8}$. Consequently
\begin{equation}\label{eq:absolute}
 |\saw(\mu)|\ll
     |\mu|^{-1/4}
     \sum_{h\ge\max(1,\,2/|\mu|)}h^{-5/4}\ll1.
\end{equation}
The last comparison follows by integration if $|\mu|<2$; if
$|\mu|\ge2$, the full convergent sum is bounded and
$|\mu|^{-1/4}\le2^{-1/4}$. This proves absolute convergence and
the bound independent of the nonzero parameter.

Substitute $h=h_0j$ in \eqref{eq:formula}. The numbers $c_h$
and $m_h$ become exactly those for parameter $\mu h_0$ and
index $j$, whereas $1/h$ contributes the extra factor
$1/h_0$. This proves \eqref{eq:scaling}. For an odd integer
$d$, the reduced denominator of $d^2/4$ is $4$, so $h_0=2$.
Equation \eqref{eq:scaling} now gives the asserted doubling
identity, for negative odd integers as well as positive ones.

\subsection{The size at the two ends of the punctured line}

The global boundedness has a sharper shape. For every fixed
$0<\epsilon<1/2$ and nonzero $\mu$,
\[
 |\saw(\mu)|\ll_\epsilon
           \min\bigl(|\mu|,|\mu|^{-1/2+\epsilon}\bigr).
\]
Indeed, on a rational square the first active $h_0$ satisfies
$|\mu|h_0\ge2$; use \eqref{eq:scaling} and the global bound.
At irrational squares the value is zero. Moreover
$\saw(2/d)=\saw(2)/d$ for every positive integer $d$, so the
linear order at zero cannot be improved. Extending the limiting
function by zero would make it continuous at zero, although the
defining finite sums at zero diverge. For $|\mu|\ge2$ repeat
\eqref{eq:absolute} with the divisor estimate
$d(m)\ll_\epsilon m^{\epsilon/2}$. Each active inner sum divided
by $c_h^2$ is $O_\epsilon(c_h^{-1/2+\epsilon})$; the extra
$1/h$ makes this summable.

Even a uniform bound $O(|\mu|^{-1/2})$ at infinity is false.
Set $d=\operatorname{lcm}(1,\ldots,K)$, $\mu=2d$. For every
reduced fraction $u/v\in[1/2,1)$ with $v\le K$, the integer
$b=du/v$ is a divisor of $d^2$ in $[d/2,d)$, since $dv/u$ is also
an integer. Distinct fractions give distinct divisors. Their number
is $\gg K^2$ by the elementary summatory totient estimate, or tends
to infinity already on $u=v-1$. In the $h=1$ term of
\eqref{eq:formula} all their weights are positive, so
$\sqrt d\,\saw(2d)\gg K^2$. This disproves the bare endpoint
upper bound, not the bound with an arbitrarily small power loss.

In fact no fixed logarithmic factor restores that endpoint.
If $D(n)$ denotes the number of positive divisors of $n$, then for every
positive integer $d$ one has
\[
 \frac{D(d)}{1+\log d}\ll \sqrt d\,\saw(2d)\ll D(d^2).
\]
For the lower bound distribute the $D(d)$ divisors into
$J\ll1+\log d$ dyadic intervals. By Cauchy's inequality there are
at least $D(d)^2/(2J)$ ordered pairs $u\le v$ of divisors in the
same interval. Each yields $b=du/v\mid d^2$ with $d/2<b\le d$;
at most $D(d)$ pairs yield the same $b$, and the half-weight at $b=d$
costs at most a factor of two. Their $h=1$ weights in
\eqref{eq:formula} prove the lower bound.
For the upper bound its $h$-term after multiplication by $\sqrt d$
is $O(h^{-3/2}D(d^2h^2))$, and
$D(d^2h^2)\le D(d^2)D(h^2)$ with
$\sum_h h^{-3/2}D(h^2)<\infty$. For the product $d$ of the
first $k$ primes one has $D(d)=2^k$ and, even by Bertrand's
postulate alone, $\log d\ll k^2$. Thus along these integer
parameters $\sqrt d\,\saw(2d)$ exceeds every fixed power of
$1+\log d$. This concerns the limiting values only.

\subsection{What a quadratic row estimate already gives}
Another antecedent becomes visible on transposing the integer layers
in one triangle. For $k\ge1$, $\mu>0$, let $L=\lfloor\mu k\rfloor$
and $T_k=\#\{1\le m\le L:m^2/(\mu^2 k)\in\mathbb Z\}$. Then
\[
 \sum_{l\le k}\lfloor\mu\sqrt{kl}\rfloor
     =(k+1)L-\sum_{m=1}^L\left\lceil m^2/(\mu^2k)\right\rceil .
\]
Use $\lceil x\rceil=x+1/2-\psi(x)-\mathbf1_{x\in\mathbb Z}$ and
$\sum_{l\le k}\sqrt l=(2/3)k^{3/2}+\sqrt k/2+\zeta(-1/2)
+O(k^{-1/2})$. Inserting $L=\mu k-\{\mu k\}$ cancels the terms
of size $k\{\mu k\}$, giving
\[
 \sum_{l\le k}\psi(\mu\sqrt{kl})
  =\mu\zeta(-1/2)\sqrt k
      -\sum_{m\le\mu k}\psi\bigl(m^2/(\mu^2k)\bigr)-T_k+O_\mu(1).
\]
For $\mu^2=A/B$ reduced, integrality forces
$Ak/(Ak,B)\mid m^2$, so these $m$ are multiples of an integer
$\gg_\mu\sqrt{k}$; for irrational $\mu^2$ there are none.
Huang and Li \cite[Theorem~1]{HuangLiPopov}, with their
$a=k$, $b=\mu k$, and $\alpha=1/\mu^2$, bound the quadratic
rounding error by $k^{1/2+o(1)}$ for fixed $\mu$. Thus the
individual row scale was already available, not its signed mean
over $k$. At $\mu=2$, the quantity $F(4k)$ of Chamberland and
Dilcher \cite[Proposition~2.1(b)]{ChamberlandDilcher} is exactly
the floor sum in the first display; their finite row identity is
distinct from the averaged limit below.

\subsection{The known value at the doubled parameter}

We record the specialization at $\mu=2$, previously proved by
Kalinin, Lupercio and Shkolnikov
\cite[Corollary~6.2, equations (10)--(11)]{KLS2026}.
There is also a quantitative result for this parameter in
Lupercio and Shkolnikov \cite[Theorem~7.2, (7.6), (7.11)]{LSparabola}.
Their triangular sum is over $1\le i<n\le N$ with the same
sawtooth at $2\sqrt{ni}$. Reflecting in the diagonal gives the
square sum, with the diagonal contributing exactly $-N/2$.
For integer $N$, their $O(N\log^2(2N))$ remainder thus gives
$O(N^{-1/2}\log^2(2N))$ after our normalization, even after the
$O(N)$ boundary adjustment to $1<k,l<N$. The same rate follows at
$\mu=-2$, although the sawtooth is not odd at its jumps. Indeed
$\psi(-x)=-\psi(x)-\mathbf1_{x\in\mathbb Z}$, and at $\mu=2$
the exceptional pairs have $kl$ a square. Their number in the full
square is
\[
 \sum_{\substack{d\le N\\d\ {\rm squarefree}}}
     \left\lfloor\sqrt{N/d}\right\rfloor^2
 \le N(1+\log N),
\]
by writing $k=ds^2$, $l=dt^2$. Thus these quantitative special
cases do not give a formula at variable $\mu$. The recovery of the
known value here also explains the half-weight in the divisor sum.

\begin{proposition}\label{prop:two}
One has
\begin{align}
 \saw(2)
  &=\frac4{3\pi}\frac{\zeta(3/2)}{\zeta(3)}
                 \left(\zeta(2)-\frac12\zeta(3)\right)
                 \label{eq:two}\\
  &=\frac83\zeta(-1/2)
                 \left(1-2\frac{\zeta(2)}{\zeta(3)}\right).\nonumber
\end{align}
\end{proposition}

\begin{proof}
At $\mu=2$, \eqref{eq:formula} is
\[
 \frac4{3\pi}\sum_{h\ge1}h^{-3}
       \sum_{\substack{b\mid h^2\\b\le h}}^{*}b^{3/2}.
\]
The integers $b$ and $h^2/b$ have the same squarefree part.
Write them uniquely as
\[
 b=st^2,\qquad h^2/b=sr^2,\qquad h=srt,
\]
where $s$ is squarefree and $r,t$ are positive integers.
The restriction is $t\le r$, with half weight at $t=r$,
and the summand $h^{-3}b^{3/2}$ becomes
$s^{-3/2}r^{-3}$. For a fixed $r$ the weighted number of
choices for $t$ is $r-1/2$. Thus the absolutely convergent sum
factors as
\[
 \frac4{3\pi}
   \left(\sum_{\substack{s\ge1\\s\text{ squarefree}}}s^{-3/2}\right)
   \left(\sum_{r\ge1}\frac{r-1/2}{r^3}\right)
 =\frac4{3\pi}\frac{\zeta(3/2)}{\zeta(3)}
                  \left(\zeta(2)-\frac12\zeta(3)\right).
\]
The first factorization uses the Euler product for the squarefree
series. The Riemann functional equation gives
$\zeta(-1/2)=-\zeta(3/2)/(4\pi)$, which yields the second form.
\end{proof}

The fixed-parameter hypothesis is relevant to the method.
For example, the last term in \eqref{eq:uniform} need not be
small relative to $N^{3/2}$ when $c$ grows much faster than $N^2$.
Nor does \eqref{eq:absolute} assert uniform convergence near
$\mu=0$: for $\mu$ sufficiently small relative to $N$ the
finite sum remains close to the divergent zero-parameter value
in \eqref{eq:zero}. These estimates determine the limiting
function without giving a pointwise lattice-discrepancy estimate
at a prescribed growing frequency.

\begin{remark}[An example near the doubled parameter]
Put $\mu_N=2+\sqrt2/(100N^2)$. Its square is irrational, so
$\saw(\mu_N)=0$, whereas $\saw(2)>0$. For $k,l\le N$ and
$t=2\sqrt{kl}$, the next integer $m=\lfloor t\rfloor+1$ has
$m^2-t^2\ge1$, giving $m-t\ge1/(4N+1)$. Since
$(\mu_N-2)\sqrt{kl}\le\sqrt2/(100N)$, no floor changes.
Consequently the normalized sums at $\mu_N$ and at $2$ differ by
$O(N^{-1/2})$. In particular a uniform bound on the limiting values
does not give uniform convergence near $2$.
\end{remark}

\subsection{Continuity and arbitrarily slow approach}

The limiting function is continuous at precisely the nonzero
parameters whose squares are irrational. Indeed, \eqref{eq:scaling}
and the absolute bound give $|\saw(\mu)|\ll 1/h_0$ at rational
squares. In a bounded interval there are only finitely many such
parameters with $h_0\le B$, since the reduced denominator of
$\mu^2/4$ divides $h_0^2$. At each remaining nonzero resonant
parameter the limit is nonzero and irrational squares are dense.

Although Proposition~\ref{prop:metric-rate} gives a rate on a set
of full measure, there is a complementary category statement.
For any prescribed positive sequence $u_N\to0$, on a dense
$G_\delta$ set of irrational-square parameters in the punctured
line one has
\[
 \limsup_{N\to\infty}\frac{|\mathcal S_N(\mu)|}{u_N}=\infty,
 \qquad \mathcal S_N(\mu)\longrightarrow0.
\]
Here is a direct proof. In any open interval pick an interior
point $\mu_0$ with nonzero rational square, so
$|\mathcal S_N(\mu_0)|\to|\saw(\mu_0)|>0$.
For each integer $j\ge1$ and each $K$ pick an integer $N\ge K$
so large that $|\mathcal S_N(\mu_0)|>j u_N$.
The finite sum is right-continuous and piecewise affine in $\mu$.
Consequently a nonempty open subinterval satisfies the same strict
inequality. The union over $N\ge K$ of the interiors of these
strict-inequality sets is thus open dense. Intersect over $j,K$
and remove the countable set of rational-square parameters; the
Baire category theorem and Theorem~\ref{thm:main} conclude the proof.
In particular convergence is not uniform on any interval, even if
rational squares are omitted: for arbitrarily large $N$, nearby
irrational squares give $|\mathcal S_N(\mu)|>|\saw(\mu_0)|/2$.
This does not contradict an almost-everywhere estimate with a
parameter-dependent constant.

\section{The transition at a nonzero parameter}\label{sec:profile}

A fixed resonant value persists when the parameter moves by $o(1/N)$,
not merely on intervals so small that all floors remain unchanged.
At the scale $1/N$ it has the following profile. Put
\[
 \chi(z)=\tfrac32\int_0^1 t^{1/2}\e(zt)\,dt,\qquad
 P(z)=\Re\chi(z)-\Im\chi(z).
\]

\begin{theorem}\label{thm:profile}
Fix $\mu_0>0$, put $c_h=h\mu_0$, $m_h=c_h^2/4$, and let
$\mu_N\to\mu_0$. If $N(\mu_N-\mu_0)\to\tau\in\mathbb R$, then
\begin{equation}\label{eq:profile}
 \lim_{N\to\infty}\mathcal S_N(\mu_N)
   =\frac{16}{3\pi}\sum_{\substack{h\ge1\\m_h\in\mathbb Z}}
      \frac1{h c_h^2}
      \sum_{\substack{b\mid m_h\\b\le\sqrt{m_h}}}^{*}
        b^{3/2}P(2b\tau/\mu_0).
\end{equation}
If $N|\mu_N-\mu_0|\to\infty$, then $\mathcal S_N(\mu_N)\to0$.
At a negative center apply the result to $-\mu_N$ and reverse
the sign. No uniformity as the center tends to zero is asserted.
\end{theorem}

\begin{proof}
It suffices first to take integer $N$ and a fixed harmonic $h$.
Write $c=h\mu_0$, $c_N=h\mu_N$, $\Delta_N=\mu_N-\mu_0$,
$\alpha_N=c_N^2/(4b)$, and $\alpha=c^2/(4b)$. In
\eqref{eq:Ib} only boundedly many $b>0$ remain after the
symmetric tails, nonpositive frequencies, and odd term in
\eqref{eq:square}, at a total cost $O_{c}(N\log(2N))$ uniformly
for $c_N$ near $c$. For $b<c/2$, the gap at the lower angular
endpoint is bounded away from zero in \eqref{eq:lowererror}.
Equations~\eqref{eq:mainterm} and \eqref{eq:uppererror} leave
the Gaussian contribution on $k\le 4b^2N/c_N^2$. Moving that
cutoff to $\kappa N$, where $\kappa=4b^2/c^2<1$, costs
$o(N^{3/2})$. If $b>c/2$, the lower endpoint lies strictly
outside; its integral and the upper tails contribute only
$O_{c}(N\log(2N))$.

If $\alpha\notin\mathbb Z$, geometric summation with weight $\sqrt k$
is $O_c(\sqrt N)$ since $\|\alpha_N\|$ stays bounded below.
If $\alpha\in\mathbb Z$ and $N\Delta_N\to\tau$, Riemann summation gives
\[
 N^{-3/2}\sum_{k\le\kappa N}\sqrt k\,\e(\alpha_N k)
 \longrightarrow
 \int_0^\kappa x^{1/2}\e\bigl(ch\tau x/(2b)\bigr)\,dx
 =\tfrac23\kappa^{3/2}\chi(2b\tau/\mu_0).
\]
If $N|\Delta_N|\to\infty$, partial summation bounds its left
side by $O_c(1/(N|\Delta_N|))$, since
$\|\alpha_N\|\asymp_{c,h}|\Delta_N|$.

At the grazing index $b=c/2\in\mathbb N$ one must keep the lower
Fresnel endpoint even when $c_N/2<b$. Put $d_N=1-c_N/(2b)$ and
$F_b(u)=\int_u^\infty\e(-bt^2)\,dt$. For
$k\le\min(N,4b^2N/c_N^2)$ the upper endpoint can be sent to
$+\infty$ with the summed cost in \eqref{eq:uppererror}.
The remaining $O_c(1+N|\Delta_N|)$ rows each cost $O_c(\sqrt N)$
by \eqref{eq:square} and bounded Fresnel integrals; we may therefore
use the upper limit $k=N$ for the retained sum as well. For bounded
$N\Delta_N$, $F_b(d_N\sqrt k)=F_b(0)+O_c(N^{-1/2})$ uniformly.
Thus we have the same Riemann sum with $\kappa=1$ and half the full
Gaussian, from \emph{either} side. For unbounded $N|\Delta_N|\to\infty$,
use instead
\[
 \left|\frac{d}{dx}\{\sqrt x F_b(d_N\sqrt x)\}\right|
 \le C_b x^{-1/2}+|d_N|/2.
\]
Its supremum plus its total variation is $O_c(\sqrt N+N|\Delta_N|)$.
Here $\alpha=b\in\mathbb Z$. Partial summation at $\alpha_N$ gives
$O_c((N|\Delta_N|)^{-1}+N^{-1/2})$ after normalization, which
again tends to zero.

The two triangles and the remaining Gaussian constants are precisely
those in \eqref{eq:fixedlimit}. Thus each resonant summand there is
multiplied by $\chi(2b\tau/\mu_0)$ in the finite transition. To sum
in $h$, observe that \eqref{eq:modes} and Lemma~\ref{lem:smoothing}
have common constants on a compact neighborhood of $\mu_0$ in
$(0,\infty)$: for $c_N<1$ the nonstationary estimates following
\eqref{eq:uppercost} are uniform as $c_N$ is bounded below.
The normalized sine-series tail past $A$ is therefore
$O_{\mu_0}(A^{-1/4})+o(1)$ as in the proof of
Theorem~\ref{thm:main}. First pass to the limit in the first $A$
terms. Then let $A\to\infty$ and use
$-\sqrt2\Im(\e(-1/8)\chi)=\Re\chi-\Im\chi$.
The uniform jump count in Section~\ref{sec:smoothing} permits
reflection at negative centers. Passing from a real height to
its adjacent integer changes the normalized sum by $O(N^{-1/2})$
and the detuning $N\Delta_N$ by $o(1)$.
\end{proof}

The series in \eqref{eq:profile} converges uniformly in $\tau$ by
\eqref{eq:formula} and $|\chi|\le1$. Write $\mathcal F_{\mu_0}(\tau)$
for its sum; it is continuous and at zero equals $\saw(\mu_0)$.
Its tails oscillate on both sides of every positive resonant center.
Indeed let $w_{h,b}$ denote the positive coefficient of $P$ in
\eqref{eq:profile}, including the half weight at the diagonal, and put
$t=2\tau/\mu_0$. For $|t|\ge1$,
\begin{equation}\label{eq:profile-tail}
 \begin{aligned}\mathcal F_{\mu_0}(\tau)&=\frac{3}{4\pi t}\,Q_{\mu_0}(t)
                 +O_{\mu_0}(|t|^{-3/2}),\\
 Q_{\mu_0}(t)&=\sum_{h,b}\frac{w_{h,b}}{b}
       \bigl(\sin(2\pi bt)+\cos(2\pi bt)\bigr).\end{aligned}
\end{equation}
To see this, integrate $\chi(z)$ by parts once. The endpoint at $1$
contributes $3\e(z)/(4\pi i z)$; the remaining integral is
$O(|z|^{-3/2})$, since
$\int_0^1 x^{-1/2}\e(zx)\,dx=O(|z|^{-1/2})$
by scaling and one integration beyond $|z|x=1$. Taking the real part
minus the imaginary part and summing is justified by
$\sum_{h,b}w_{h,b}<\infty$ and $b\ge1$.

The integers $b$ make $Q_{\mu_0}$ continuous and one-periodic with
mean zero. If $\mu_0^2$ is rational then $Q_{\mu_0}(0)>0$, so
$Q_{\mu_0}(t_0)<0$ at some $0<t_0<1$. For integers $n$ of sufficiently
large absolute value, the profile at $t=n$ and $t=n+t_0$ therefore
has opposite signs. In particular it changes sign infinitely often
on each side and its $O_{\mu_0}(|t|^{-1})$ decay cannot be improved
to little-$o$. This tail computation alone is for the limiting profile.
A finite-sum range at growing detuning is established next. In particular, for
arbitrarily large fixed $\tau>0$ the sums along
$\mu_N=\mu_0+\tau/N$ have a strictly negative limit, although
$\saw(\mu)\ge0$ at every fixed $\mu>0$.

\subsection{An effective transition near rational-square centers}

\begin{proposition}\label{prop:effective-profile}
Fix a compact interval $I\subset(0,\infty)$. Let $c\in I$ have
rational square, and let $r$ be the least positive integer for which
$r^2c^2/4$ is integral. There is a constant $a_I>0$ such that for
$2\le A\le\sqrt N$, $|\tau|\le N^{1/5}$ and
$r^2 A^2|\tau|\le a_I N$,
\begin{equation}\label{eq:effective-profile}
 \left|\mathcal S_N(c+\tau/N)-\mathcal F_c(\tau)\right|
 \ll_{I,\varepsilon} N^\varepsilon\!
 \left(A^{-1/2}+\frac{r^2+1+|\tau|}{\sqrt N}
                   +\frac{\sqrt A(1+|\tau|)^2}{N}\right).
\end{equation}
In particular at each fixed such $c$ the error is
$O_{c,\varepsilon}(N^{-1/5+\varepsilon})$ uniformly for
$|\tau|\le N^{1/5}$. The constants in the uniform estimate do
not depend on the choice of $c$ within $I$.
\end{proposition}
\begin{proof}
Take integer $N$ first, and put $\mu=c+\tau/N$,
$y_0=h^2c^2/4$, $y'=h^2\mu^2/4$. We may take $N$ sufficiently
large that $\mu$ lies in a fixed positive enlargement of $I$.
Smooth with $\delta=N^{-1}$ as in
Proposition~\ref{prop:resonant-rate}. The smoothing and strict-square
errors are $O_{I,\varepsilon}(N^{-1/2+\varepsilon})$. Truncating
the smoothed series at $h\le A$ and replacing its retained smoothing
coefficients by one costs
$O_{I,\varepsilon}(N^\varepsilon A^{-1/2})$:
sum \eqref{eq:uniform} divided by $hN^{3/2}$ between $A$ and
$N^{1+\eta}$ with sufficiently small $\eta>0$, using Fourier decay
past this last cutoff and $|1-\widehat\rho(h/N)|\ll h/N$ below $A$.
The profile tail costs the same by the divisor bound in
\eqref{eq:profile}.

For $h\le A$ we have $|y'-y_0|\ll_I a_I/r^2$. Since
$y_0$ has denominator dividing $r^2$, every nonresonant nearest
multiple $j$ of $b$ has $|j-y'|\gg 1/r^2$ if $j\ne y_0$,
on choosing $a_I$ sufficiently small.
Their total contribution before normalization is
$O_{I,\xi}(r^2\sqrt{Nh}\,h^\xi)$ by the grouping in
\eqref{eq:geometric}; only an integer within $1/2$ of $y'$
needs the factor $r^2$, the others form a harmonic sum.
For $hc/2\notin\mathbb Z$,
$\|hc/2\|\gg_I 1/(r^2h)$, by comparing the unequal integers
$h^2(r^2c^2/4)$ and $r^2k^2$ for the nearest $k$. Thus
$h|\mu-c|/2\le\|hc/2\|/2$, so the nonexact lower endpoints
remain on the same side. Their additional cost over $h\le A$
with the Fourier weights is $O_{I,\varepsilon}(r^2N^{-1/2+\varepsilon})$.
Indeed, if $c/2$ is rational its denominator divides $r$;
otherwise the multiples on $H\le h<2H$ have separation
$\gg_I1/(r^2H)$ on the unit circle and from zero. Ordering
their distances gives the analogue of \eqref{eq:boundary-spacing}
with a factor $r^2$. The upper Fresnel errors and the nonclosest
lower errors are already covered by \eqref{eq:uppercost} and
\eqref{eq:lowererror}; the finitely many small $h$ with
$h\mu<1$ obey the nonstationary bound after \eqref{eq:uppercost}.

At a grazing $b=hc/2\in\mathbb N$, the lower Fresnel endpoint
is $-(\tau/(cN))\sqrt k$. Relative to the half-line at zero this
changes the integral by at most its displacement times the
$O_I(\sqrt k)$ prefactor in \eqref{eq:square}. Summing in $k$
costs $O_I(|\tau|N)$ before normalization, from either side.
The $O_I(1+|\tau|)$ rows between the two upper cutoffs each cost
$O_I(\sqrt{N/b})$; all other upper tails are as in \eqref{eq:uppercost}.

For an interior resonant $b$ set $\kappa_b=4b^2/(h^2c^2)$, using
$\kappa_b=1$ and half the coefficient at grazing. In
\eqref{eq:mainterm} moving the row cutoff to $\kappa_b N$ costs
$O_I((1+|\tau|)/(N\sqrt b))$ after normalization. Here
$\kappa_b N\gg_I1$ for $b\ge1$, since $A\le\sqrt N$, so the
unit endpoint error is included. Replacing the amplitude $h\mu$
by $hc$ costs $O_I(|\tau|/N)$ times the corresponding absolute
leading bound $O_I(b^{3/2}/h^2)$. Since $y_0/b$ is integral, the
remaining exponential is the product of the linear detuning and
a quadratic error of size $O_I(b\tau^2/N)$ in its phase
for $k\le\kappa_bN$. The Riemann sum of
$x^{1/2}\e(h^2 c\tau x/(2b))$ on $[0,\kappa_b]$ has error
$O_I(N^{-1}\sqrt{\kappa_b}(1+b|\tau|))$ by total variation.
The integral gives exactly the term of \eqref{eq:profile}, as in
Theorem~\ref{thm:profile}. Multiplying by the prefactor
$O_I(h/b^{3/2})$, using $b\ll_I h$ and $O_{I,\xi}(h^\xi)$
resonant divisors per $h$, and summing with weights $1/h$ proves
\eqref{eq:effective-profile}.

For real heights use the adjacent integer, with error $O_I(N^{-1/2})$, decreasing $A$ by a bounded factor if necessary.
Changing $\tau$ by $O(|\tau|/N)$ costs
$O_{I,\xi}((|\tau|/N)^{1/2-\xi})$ in the profile: $P'$ is
bounded and the resulting series is majorized by
$\sum_h h^{-3/2+\xi}\min(1,h|\tau|/N)$.
This is absorbed by the first term of \eqref{eq:effective-profile}.
For fixed $c$ choose $A$ a suitably small constant times $N^{2/5}$
to obtain the last assertion.
\end{proof}

At a negative center apply the reflection formula, whose jump error
is $O(N^{-1/2}\log(2N))$. In particular, for each fixed nonzero
resonant center the tail expansion \eqref{eq:profile-tail} now
describes the signs of the finite sums at the indicated opposite
phases of the period for $1\ll |\tau|\le N^{1/5-\eta}$ and fixed
$\eta>0$: the approximation error is $o(1/|\tau|)$ there.

\subsection{Mean square on parameter intervals}

\begin{proposition}\label{prop:mean-square}
Let $I$ be a compact interval of positive length not containing zero.
For every $\varepsilon>0$,
\[
 \|\mathcal S_N-\saw\|_{L^2(I)}\ll_{I,\varepsilon} N^{-1/2+\varepsilon}.
\]
More generally, for $2\le p<\infty$ the $L^p(I)$ norm is bounded below
by a positive constant times $N^{-1/p}$ and above by
$O_{I,p,\varepsilon}(N^{-1/p+\varepsilon})$.
\end{proposition}

\begin{proof}
We first work with integer $N$, a positive interval $I$, and the
full square, with the $O(N^{-1/2})$ boundary cost as before.
Write $c=h\mu$, $y=c^2/4$. To obtain a mean square we retain
cancellation in the lower Fresnel endpoint nearest to $c/2$. For
$c\ge1$, let $b\ge1$ be a closest positive integer, $x=c/2-b$.
Here $b\asymp_I h$. If $|x|>1/8$, the second bound in
\eqref{eq:lowererror} costs $O(N)$ after summing in $k$.
When $0<|x|\le1/8$, the lower-end error sum is, up to a sign,
\[
 \frac{c}{b^{3/2}}\sum_{k<N}\sqrt k\,\e(yk/b)
       F_1\bigl(|x|\sqrt{k/b}\bigr),
 \qquad F_1(s)=\int_s^\infty\e(-t^2)\,dt .
\]
This identity follows by subtracting the full or zero lower half-line
in \eqref{eq:square}; its sign depends only on the side of $c/2$,
not on $k$. The upper endpoint is still estimated separately by
\eqref{eq:uppercost}. The coefficient $\sqrt k F_1(|x|\sqrt{k/b})$
has supremum plus total variation
$O(\sqrt N+N|x|/\sqrt b)$, by differentiation and the boundedness of
$F_1$. Since $y/b=b+2x+x^2/b$, one has $\|y/b\|\asymp |x|$ here.
Partial summation therefore bounds this contribution, divided by
$N^{3/2}$, by
\[
 O_I\left(h^{-1/2}\min\{1,(N\|c/2\|)^{-1}\}+N^{-1/2}\right).
\]
At $x=0$ the lower-end error is zero with our half-weight convention.
Terms with $c<1$ contribute $O_I(N)$ before normalization.

For the interior terms grouped at an integer $m$ nearest to $y$ in
\eqref{eq:geometric}, keep \emph{both} alternatives of that bound.
Each such $b$ divides $m$ and $b\le c/2$; its normalized cost is at most
a constant times $\min(c^{-1/2},\sqrt c/(N\|y\|))$. The main range
is empty if $c<2$. Thus the entire nearest group costs
\[
 O_{I,\xi}\bigl(h^{-1/2+\xi}
              \min\{1,h/(N\|\mu^2h^2/4\|)\}\bigr)
\]
for every $\xi>0$, with the minimum interpreted as one at an integer.
The other groups, nonclosest endpoints and remaining errors cost in total
$O_{I,\xi}(N^{-1/2}\log^2(2hN)+N^{-1}\sqrt h\,h^\xi)$, by the
proof of \eqref{eq:uniform}.

For $z(\mu)=h\mu/2$ or $h^2\mu^2/4$ on $I$ we have
$|\{\|z(\mu)\|<v\}|\ll_I v$, uniformly for $h\ge1$ and
$0<v<1/2$, by change of variables as in Proposition~\ref{prop:metric-rate}.
Integrating by dyads in the distance to an integer yields
\[
 \int_I\min\{1,(d/\|z(\mu)\|)^2\}\,d\mu\ll_I\min(1,d)
 \qquad(d>0).
\]
Apply this first with $d=1/N$ and then with $d=h/N$ to the two capped
terms. We obtain
\[
 N^{-3/2}\|T(h\mu,N)\|_{L^2(I)}
 \ll_{I,\xi}N^{-1/2}\bigl(\log^2(2hN)+h^\xi\bigr)
                                  +N^{-1}h^{1/2+\xi}.
\]
This argument averages neither an uncapped reciprocal distance nor a
product of two such distances.

Use $\delta=N^{-1}$ for the smoothed sawtooth, truncating at
$H=N^{1+\eta}$ as in Proposition~\ref{prop:resonant-rate}.
Its smoothing error is $O_{I,\xi}(N^{-1/2+\xi})$, uniformly on $I$,
by \eqref{eq:exception} and \eqref{eq:uniform}; its Fourier tail is
$O_I(N^{-1/2})$ for sufficiently many integrations in the fixed
kernel. Summing the last display with weights $1/h$ by Minkowski's
inequality proves the $L^2$ bound upon taking $\eta,\xi$ sufficiently
small. There is also a uniform $O_I(1)$ bound for $\mathcal S_N$
on $I$, by the summable mode estimate \eqref{eq:modes} and the
uniform smoothing argument in Theorem~\ref{thm:profile}.
Since $\saw=0$ almost everywhere, interpolation gives the asserted
upper bounds. Reflection in the parameter costs at most
$O(N^{-1/2}\log(2N))$ by the uniform jump count. Adjacent integer
heights differ by $O(N^{-1/2})$ for the original sums on either side.

Finally choose a nonzero resonant $\mu_0$ in the interior of $I$.
On a fixed small interval of $\tau$ about zero its absolute profile is
bounded below. For any sequence of real $N\to\infty$, off a countable
set of $\tau$ one has $\saw(\mu_0+\tau/N)=0$ at all these heights.
Fatou's lemma after $\mu=\mu_0+\tau/N$ gives
$\liminf N\|\mathcal S_N-\saw\|_{L^p(I)}^p>0$.
This lower bound holds for all $1\le p<\infty$; the matching power
up to an arbitrarily small loss is asserted only when $p\ge2$.
\end{proof}

\subsection{Concentration above the second moment}

For a negative center put
$\mathcal F_{\mu_0}(\tau)=-\mathcal F_{-\mu_0}(-\tau)$.
If $I=[a,b]$ with $a<b$, write $J_{I,\mu_0}=\mathbb R$ for an
interior point, $J_{I,a}=[0,\infty)$ and $J_{I,b}=(-\infty,0]$.

\begin{theorem}\label{thm:atomic}
Let $I$ be a compact interval of positive length not containing zero.
For $2<p<\infty$ and every continuous $g$ on $I$,
\begin{equation}\label{eq:atomic}
 \lim_{N\to\infty}N\int_I g(\mu)|\mathcal S_N(\mu)-\saw(\mu)|^p\,d\mu
 =\sum_{\substack{\mu_0\in I\\\mu_0^2\in\mathbb Q}}
     g(\mu_0)\int_{J_{I,\mu_0}}|\mathcal F_{\mu_0}(\tau)|^p\,d\tau .
\end{equation}
The series is absolutely convergent, and its value for $g=1$ is
strictly positive. Thus the $L^p$ norm is asymptotic to an explicit
positive constant times $N^{-1/p}$ for $p>2$.
\end{theorem}

\begin{proof}
Work first on a positive $I$. For an integer $A\ge1$ retain the
first $A$ sine modes of \eqref{eq:fourier} with the limiting
coefficients, and call the resulting normalized sum $G_{N,A}$.
We may take the full square for these modes: returning to the
strict square costs $O_A(N^{-1/2})$ for fixed $A$ and the original
sawtooth boundary cost is $O(N^{-1/2})$. We first show
\begin{equation}\label{eq:truncated-concentration}
 \lim_{A\to\infty}\limsup_{N\to\infty}
 N^{1/p}\|\mathcal S_N-G_{N,A}\|_{L^p(I)}=0 .
\end{equation}
In the proof of Proposition~\ref{prop:mean-square}, integrating
$\min(1,(d/\|z\|)^p)$ instead of its square still costs
$O_{I,p}(\min(1,d))$ for $p>1$. The scaled contribution of the
closest endpoint to the tail $h>A$, with its weight $1/h$, is
therefore $O(\sum_{h>A}h^{-3/2})$. For the nearest interior
groups through $h=N$ it is
\[
 O_{I,p,\xi}\left(\sum_{h>A} h^{-3/2+1/p+\xi}\right).
\]
For $h>N$ use the cap $1$ instead; their scaled cost is
$O(N^{-1/2+1/p+\xi})$. The remaining mode errors, summed up to
$H=N^{1+\eta}$, cost
\[
 O_{I,p,\xi}\bigl(N^{1/p-1/2}\log^3(2N)
                 +N^{1/p-1}H^{1/2+\xi}\bigr).
\]
Because $p>2$, we can choose $\xi,\eta>0$ so the series converges
and all these powers tend to zero. The uniform smoothing error at
$\delta=N^{-1}$ and the Fourier tail past $H$ are also
$o(N^{-1/p})$. For each of the finitely many $h\le A$, the same
mode bounds give a bounded scaled $L^p$ norm, so replacing
$\widehat\rho(h/N)$ by $1$ costs $o(1)$ after scaling. This proves
\eqref{eq:truncated-concentration}; at $p=2$ the displayed series
is no longer summable by this argument.

At fixed $A$ only a finite set $E_A$ of centers in $I$ has
$h^2\mu_0^2/4\in\mathbb N$ for some $h\le A$. Every possible
lower grazing endpoint $h\mu_0/2\in\mathbb N$ belongs to this
set. In $|\mu-\mu_0|\le L/N$ the fixed-mode proof of
Theorem~\ref{thm:profile} and dominated convergence give the
right side of \eqref{eq:atomic} for the profile truncated to
$h\le A$ and the interval $J_{I,\mu_0}\cap[-L,L]$. These
neighborhoods are disjoint for sufficiently large $N$.
On their complement the two capped distance terms for fixed
$h\le A$ have total scaled $p$th integral $O_{I,A,p}(L^{1-p})$
for $L\ge1$: near each of finitely many roots the distance to the
nearest integer is comparable to $|\mu-\mu_0|$, by its nonzero
derivative; away from all roots the uncapped expressions are
$O_{I,A}(1/N)$. The regular errors are $O_{I,A}(N^{-1/2}\log^2(2N))$.
Taking $N\to\infty$ and then $L\to\infty$ proves the finite-mode
formula, including one-sided integrals at endpoints.

For completeness, its sum over centers also converges directly.
Write $r$ for the least positive integer with
$r^2\mu_0^2/4\in\mathbb N$. The admissible $h$ are exactly the
multiples of $r$, by taking prime valuations in the denominator
of $\mu_0^2/4$. The kernel satisfies $P(z)\ll(1+|z|)^{-1}$, so
$\|P(2b\cdot/\mu_0)\|_p\ll_{I,p}b^{-1/p}$. Using
$b\le h\mu_0/2$ and the divisor bound in \eqref{eq:profile},
both the truncated and full profiles have $L^p(\mathbb R)$ norm
\[
 \ll_{I,p,\xi}\sum_{r\mid h}h^{-3/2-1/p+\xi}
         \ll_{I,p,\xi} r^{-3/2-1/p+\xi}.
\]
For a given $r$ there are $O_I(r^2)$ centers, since
$r^2\mu_0^2/4$ is an integer of size $O_I(r^2)$.
The resulting series of $p$th powers converges for $p>2$ and $\xi$
small. At each center the truncated profiles converge in $L^p$
by the same summable bound. Dominated convergence now gives the
right side of \eqref{eq:atomic} as $A\to\infty$.
The finite-mode formula bounds the scaled norms uniformly in this
limit; \eqref{eq:truncated-concentration}, the triangle inequality
and H\"older's inequality therefore justify replacing $G_{N,A}$
by $\mathcal S_N$ in the weighted $p$th powers.

Finally, $\saw=0$ almost everywhere. Reflection and adjacent
integer heights have the uniform errors described after
Proposition~\ref{prop:mean-square}; multiplied by $N^{1/p}$ these
vanish. Interior rational-square centers exist in every such interval,
and their profiles are nonzero at zero, so the constant for $g=1$
is positive. This proves the theorem.
\end{proof}

\begin{proposition}\label{prop:mass-threshold}
Let $I$ be as in Theorem~\ref{thm:atomic} and $1\le p<\infty$.
The series of profile masses on its right with $g=1$ is finite
if and only if $p>4/3$. In particular,
\[
 N\int_I |\mathcal S_N(\mu)-\saw(\mu)|^p\,d\mu\longrightarrow\infty
       \qquad(1\le p\le4/3).
\]
Finiteness of the profile masses for $4/3<p\le2$ does not establish
convergence of the rescaled error measures in this range.
\end{proposition}
\begin{proof}
By reflection assume $I\subset(0,\infty)$. The preceding estimate
$\|\mathcal F_{\mu_0}\|_p\ll r^{-3/2-1/p+\xi}$ and the
$O_I(r^2)$ count prove convergence for $p>4/3$, on choosing
$\xi>0$ small enough.

Choose compact intervals $A,B\subset(0,\infty)$ of positive length
with $\max B<\min A$ and $2\sqrt{xy}$ in the interior of $I$
for $x\in A,y\in B$. For integers $a\in rA$, $b\in rB$ with
$(ab,r)=1$, put $m=ab$ and $\mu_0=2\sqrt m/r$. Its least
resonant harmonic is $r$. The $h=r$ coefficient of
$P(2b\tau/\mu_0)$ in \eqref{eq:profile} is $\gg_I r^{-3/2}$,
with a constant depending on our fixed intervals.
Cancellation by the other terms cannot remove this contribution.
Indeed, the even nonnegative kernel
$K_r(t)=r(\sin(\pi r t)/(\pi r t))^2$ has Fourier transform
$(1-|\xi|/r)_+$. Pairing each summand with it kills the sine part
and gives a nonnegative cosine integral. For the indicated $b$,
$2b/(r\mu_0)<1$, and
\[
 \int_{\mathbb R}P(2bt/\mu_0)K_r(t)\,dt
 =\tfrac32\int_0^1x^{1/2}(1-2bx/(r\mu_0))\,dx\ge 2/5 .
\]
Termwise pairing is justified by uniform convergence and $K_r\in L^1$.
Since $\|K_r\|_{p'}\ll_p r^{1/p}$, including $p=1$, this gives
$\|\mathcal F_{\mu_0}\|_p\gg r^{-3/2-1/p}$, whether or not the
norm is finite.

There are $\gg\varphi(r)^2$ such pairs for large $r$: in a fixed
interval $rA$ the count coprime to $r$ is
$|A|\varphi(r)+O(d(r))$ by inclusion--exclusion, and
$d(r)=r^{o(1)}$, $\varphi(r)\gg \sqrt r$.
The number of quadruples $ab=a'b'$ with all entries at most $Cr$
is $O_C(r^2\log(2r))$. Indeed write $a=du$, $a'=dv$ with
$(u,v)=1$, so $b=ev$, $b'=eu$. At $\max(u,v)=j$ there
are $O(j)$ choices of $u,v$ and $O_C((r/j)^2)$ choices of $d,e$.
Cauchy's inequality now yields $\gg\varphi(r)^4/(r^2\log(2r))$
distinct products $m$. Centers with different least harmonics are
distinct. Their full $p$th masses in the interior therefore majorize
a constant times
\[
 \sum_{r\ \mathrm{large}}
   \left(\frac{\varphi(r)}r\right)^4
        \frac{r^{1-3p/2}}{\log(2r)}.
\]
On a dyad $(R,2R]$ the mean of $\varphi(r)/r$ tends to
$1/\zeta(2)>0$ by the divisor identity
$\varphi(r)/r=\sum_{d\mid r}\mu(d)/d$. Convexity gives a positive
lower bound for its fourth moment. Thus the displayed series diverges
also at the endpoint $p=4/3$, by summing the reciprocal dyad indices.

Finally take any fixed finite collection of these interior centers
and disjoint windows of radius $L/N$. Since $\saw=0$ almost
everywhere, changing variables and applying Fatou's lemma with
Theorem~\ref{thm:profile} lower-bounds the liminf of the scaled
integral by their masses on $[-L,L]$. Letting $L$ and then the finite
collection increase proves the divergence assertion.
\end{proof}

The same counting argument is quantitative for the finite sums. Under
the hypotheses of Proposition~\ref{prop:mass-threshold},
\begin{equation}\label{eq:subcritical-lower}
 N\int_I|\mathcal S_N(\mu)-\saw(\mu)|^p\,d\mu
 \gg
 \begin{cases}
 N^{(2-3p/2)/7-\varepsilon},&1\le p<4/3,\\
 \log\log N,&p=4/3,
 \end{cases}
\end{equation}
for sufficiently large $N$, with constants depending on $I,p$ and
on $\varepsilon>0$ in the first line. No matching upper bound is asserted.

To prove this, keep the balanced-factor centers above and fix
$0<\nu<1/2$. From \eqref{eq:profile} one has
$\|\mathcal F_c\|_\infty\ll_{I,\xi}r^{-3/2+\xi}$, since the
admissible $h$ are multiples of $r$. Beyond $|t|\le r^{-1+\nu}$
the mass of $K_r$ is $O(r^{-\nu})$; the discarded part of the
pairing is therefore $o(r^{-3/2})$ for large $r$.
Fix a small $\delta>0$ and put $R=N^{1/(7+\nu)-\delta}$.
For $r\le R$ and $|\tau|\le r^{-1+\nu}$ use
\eqref{eq:effective-profile} with $A$ a sufficiently small constant
times $\sqrt N r^{-(1+\nu)/2}$. Its error is
\[
 \ll_{I,\xi}N^\xi\left(N^{-1/4}r^{(1+\nu)/4}
                                     +r^2N^{-1/2}\right)
       =o(r^{-3/2})
\]
uniformly if $\xi$ is sufficiently small in terms of $\nu,\delta$.
The localized pairing with $\mathcal S_N(c+t/N)$ thus still has
magnitude $\gg_I r^{-3/2}$. H\"older with the full $L^{p'}$ norm
of $K_r$ gives a scaled $p$th mass $\gg r^{-3p/2-1}$ on this
finite window. Distinct $c=2\sqrt m/r$ with $r\le R$ are separated
by $\gg_I R^{-4}$, by subtracting their rational squares; the
windows of radius at most $1/N$ are disjoint and lie in $I$ for
large $N$. Summing the center count just proved, the final dyad
in $r\le R$ costs at least a constant times
$R^{2-3p/2}/\log(2R)$ if $p<4/3$. Taking $\nu,\delta$ small enough
gives the first line of \eqref{eq:subcritical-lower}. At $p=4/3$
sum all the dyads instead: their reciprocal indices give
$\gg\log\log R\gg\log\log N$ for any fixed sufficiently small
$\nu,\delta$. Reflection preserves the conclusion on a negative
interval since $\mathcal S_N(-\mu)=-\mathcal S_N(\mu)$ almost
everywhere.

One can compute the full profile masses at $p=2$ without oscillatory
integrals. For a positive resonant $c$ put $m_h=h^2c^2/4$ and set
\[
 A_c(x)=\sum_{\substack{h\ge1\\m_h\in\mathbb Z}}\frac1{h^3}
     \sum_{\substack{b\mid m_h\\b\le hc/2}}^*
        \mathbf1_{\{2b/c\ge x\}} .
\]
With the transform convention $\widehat f(\xi)=\int f(t)\e(-t\xi)\,dt$,
the kernel in \eqref{eq:profile} has density on the positive half-line
proportional to $(1+i)\sqrt\xi$, and its reflection is conjugate.
In fact, rescaling $x$ in the integral defining $\chi$ gives
\[
 \widehat{\mathcal F}_c(\xi)=
   \frac{\sqrt2}{\pi\sqrt c}(1+i\sgn\xi)\sqrt{|\xi|}\,A_c(|\xi|)
       \quad\text{for almost every }\xi.
\]
Termwise inversion for a finite sum and the summable $L^2$ bounds
above justify this formula in $L^2$. Plancherel and nonnegative
termwise integration now give
\[
 \int_{\mathbb R}|\mathcal F_c(t)|^2\,dt
 =\frac{16}{\pi^2c^3}
     \sum_{h,h',b,b'}^{*}\frac{\min(b,b')^2}{(hh')^3},
\]
where $(h,b)$ and $(h',b')$ each range independently as in $A_c$,
with both diagonal weights retained. Summing these masses over
interior centers gives a lower bound for the liminf of the rescaled
second moment, by the same disjoint-window argument. Equality, and
the one-sided endpoint masses, do not follow from the full-line
formula alone.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\clearpage
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}